\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
 pdftitle={Least signless Laplacian eigenvalues in graphs of odd girth at least seven},
 pdfauthor={András Pongrácz},
 pdfsubject={A general n/30 bound for the least signless Laplacian eigenvalue},
 pdfkeywords={signless Laplacian, odd girth, semidefinite programming, exact certificates}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle_w}
\title{Least signless Laplacian eigenvalues\protect\\in graphs of odd girth at least seven}
\author{Andr\'as Pongr\'acz\\University of Debrecen, Institute of Mathematics\\\small ORCID: \href{https://orcid.org/0000-0002-2771-8974}{0000-0002-2771-8974}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that every finite simple graph $G$ on $n\ge1$ vertices
containing neither a triangle nor a pentagon satisfies $q_{\min}(G)<n/30$,
where $q_{\min}(G)$ is the least eigenvalue of its signless Laplacian.
Balanced blow-ups of the folded seven-cube attain $q_{\min}(G)=n/32$.
The proof optimizes a unit-vector semidefinite minimum over vertex weights
and reduces the problem to a weighted induced subgraph with constant local
edge energy. This reduction gives independent-set mass constraints, which
we combine with rooted Rayleigh inequalities, cubic walk functions, and
positive semidefinite matrices of subgraph densities. Exact independent
sampling expresses the resulting inequalities on a complete catalog of
$1141$ nine-vertex graphs and applies to graphs of every order. The
accompanying integer certificates and Python verifier make the finite
coefficient verification reproducible.
\end{abstract}



\section{Introduction}
Let $G$ be a finite simple graph with adjacency matrix $A$ and diagonal
degree matrix $D$. Its signless Laplacian is $Q=D+A$, and we denote its
least eigenvalue by $q_{\min}(G)$. The variational identity
\[
 q_{\min}(G)=\min_{x\ne0}
 \frac{\sum_{uv\in E(G)}(x_u+x_v)^2}{\sum_{v\in V(G)}x_v^2}
\]
connects this parameter with bipartiteness. In particular, it vanishes
exactly when $G$ has a bipartite connected component. We study the largest
possible ratio $q_{\min}(G)/|V(G)|$ when $G$ contains neither $C_3$ nor
$C_5$, equivalently when every odd cycle has length at least seven.
Standard background on graph spectra is provided by Brouwer and
Haemers~\cite{BrouwerHaemers}.

Our main result is the following uniform bound.
\begin{theorem}\label{thm:main}
Every finite simple graph $G$ on $n\ge1$ vertices containing neither
$C_3$ nor $C_5$ satisfies
\[
                 q_{\min}(G)<\frac{n}{30}.
\]
\end{theorem}
The proof is completed in Section~\ref{sec:exact-certificate}.
The folded seven-cube gives the coefficient $1/32$ for infinitely many
orders; its construction and spectrum are recalled below. Thus the
remaining gap between the upper bound and this lower bound is a factor
of $16/15$. Whether $q_{\min}(G)\le n/32$ holds for all graphs in this
class remains open.

For triangle-free graphs, Balogh, Clemen, Lidick\'y, Norin, and
Volec~\cite{BaloghEtAl} proved the bound $15n/94$. Cai, Chen, and
Zhang~\cite{CaiChenZhang} subsequently established the sharp coefficient
$7/50$. In the smaller class considered here,
Zhou~\cite[Theorem~1.1]{Zhou} proved the general bound $0.0569n$ by
combining local Rayleigh inequalities with exact flag certificates.
Our proof retains that spectral and counting framework and strengthens
the inequalities available at an extremal vertex weighting.

The distinction between signless Laplacian and adjacency eigenvalues is
relevant for this problem. Abiad, Taranchuk, and van
Veluw~\cite{AbiadTaranchukVanVeluw} proved
$\lambda_1(A)+\lambda_n(A)<0.0396n$ under the same forbidden-cycle
assumptions. This gives a signless Laplacian bound for regular graphs,
since then $q_{\min}=\lambda_1+\lambda_n$. It does not directly give
the corresponding assertion for arbitrary irregular graphs. The
folded seven-cube, which appears in their work, supplies the natural
candidate coefficient $1/32$. Zhou~\cite{ZhouDistanceRegular} established
its optimality within the class of generalized odd graphs of diameter
three. No such structural restriction is imposed here.
The related asymptotic moment problem for adjacency spectra at growing
odd girth is studied by Wang~\cite{Wang}.

The proof uses two kinds of positivity. First, optimizing a unit-vector
semidefinite minimum over vertex weights produces a weighted induced
subgraph with constant local edge energy. A flow argument, adapted from
Abiad, Taranchuk, and van Veluw, then bounds the weight of every
independent set by one half. Second, conditional Rayleigh inequalities,
ordinary flag squares, and inequalities for independent supports give
positive semidefinite matrices of weighted subgraph densities. Cubic
walk kernels provide test functions that are least-eigenvalue functions
on the folded seven-cube. The use of a polynomial adapted to the proposed
extremizer is related to the construction in~\cite{CaiChenZhang}.

The semidefinite viewpoint is connected with the Max-Cut relaxation
of Goemans and Williamson~\cite{GoemansWilliamson}. Spectral comparisons
with this relaxation also occur in Coutinho and
Oliveira~\cite[Proposition~5]{CoutinhoOliveira}; their optimization over
edge weights differs from the vertex-weight maximization used below.
The counting argument uses the positive-square principle of flag
algebras~\cite{Razborov}, but all identities are proved by finite
independent sampling. The language of homomorphism densities is standard
in graph limit theory~\cite{Lovasz}. Multiplying positive matrices by
nonnegative density polynomials is a moment-localization technique;
see Laurent's survey~\cite{Laurent} for its broader context.

Minimum-degree hypotheses lead to a different structural approach.
Letzter and Snyder~\cite{LetzterSnyder} showed that an $n$-vertex
$\{C_3,C_5\}$-free graph with minimum degree greater than $n/5$ is
homomorphic to a generalized Andr\'asfai graph. The weighted extremal
reduction below supplies positivity constraints without such a
minimum-degree assumption on the original graph.

\subsection{The folded seven-cube and the candidate constant}
We include the spectral calculation to specify the lower bound and the
walk functions used later. Let $\mathbb F_2^6$ be the six-dimensional
vector space over the two-element field, let $e_1,\ldots,e_6$ be its
standard basis, and put $j=e_1+\cdots+e_6$. Define $F$ to have vertex
set $\mathbb F_2^6$, joining $x$ to $x+s$ for
$s\in\{e_1,\ldots,e_6,j\}$. This is the folded seven-cube.

\begin{proposition}\label{prop:folded}
The graph $F$ is $7$-regular on $64$ vertices, has odd girth seven,
and has least signless Laplacian eigenvalue $2$. For every positive
integer $t$, its balanced blow-up with $t$ vertices in each class is
$\{C_3,C_5\}$-free and satisfies $q_{\min}=n/32$, where $n=64t$.
\end{proposition}
\begin{proof}
The seven generators are distinct and nonzero. Their only nonempty
subset with sum zero is the entire set: if $j$ is absent, independence
of the standard basis excludes a relation; if $j$ is present, every
basis vector must also be present. An odd closed walk of length less
than seven would yield, after cancelling repeated generators in pairs,
a nonempty odd subset with zero sum and fewer than seven elements.
This is impossible. Using all seven generators gives a cycle of length
seven, since no proper partial sum repeats.

For $z\in\mathbb F_2^6$ the character $x\mapsto(-1)^{z\cdot x}$ is
an adjacency eigenvector. If $z$ has $k$ nonzero coordinates, its
eigenvalue is $6-2k+(-1)^k$. The resulting eigenvalues are
$7,3,-1,-5$, and hence the least signless eigenvalue is $7-5=2$.
These $64$ characters form a basis: the sum of a nonconstant character
is zero, so distinct characters are orthogonal.

In the balanced blow-up, the subspace of vectors constant on each class
has signless eigenvalues $t(7+\lambda)$ for adjacency eigenvalues
$\lambda$ of $F$. Its orthogonal complement consists of vectors whose
coordinates sum to zero within every class; the adjacency operator
vanishes there and the degree operator is $7tI$. Thus the least
signless eigenvalue is $2t=n/32$. A forbidden odd cycle in the blow-up
would project to a forbidden odd closed walk in $F$.
\end{proof}

At uniform weights on $F$, the weighted adjacency operator $T=A/64$
has spectrum
\[
 \operatorname{spec}(T)=\{7/64,\;3/64,\;-1/64,\;-5/64\}.
\]
The polynomial
\[
 p(s)=s(s-3/64)(s+1/64)
     =s^3-s^2/32-3s/4096
\]
annihilates the two middle eigenspaces. If $\Pi$ is the orthogonal
projection onto constants, then $p(T)-(7/8192)\Pi$ is nonzero and its
image lies in the least adjacency eigenspace. Its kernel relative to
the uniform probability measure, as a function of $x$ for a fixed
root $v$, is
\[
 h_v(x)=t_3(v,x)-\frac1{32}t_2(v,x)
                -\frac3{4096}t_1(v,x)-\frac7{8192},
\]
where explicitly $t_k(v,x)=(A^k)_{vx}/64^{k-1}$; this is the kernel
of $T^k$ relative to the uniform probability measure. Consequently
$((7/64)I+T)h_v=(1/32)h_v$. This explains the choice of cubic walk features;
their Rayleigh inequalities remain valid for all weighted graphs.

\section{Weighted operators and a semidefinite minimum}\label{sec:weighted}
All graphs are finite, simple, and undirected. A graph is \emph{admissible}
if it contains neither a triangle nor a cycle of length five; these are
not required to be induced subgraphs. Any odd closed walk contains an odd
cycle of no greater length. Indeed, a closed walk with a repeated internal
vertex splits into two shorter closed walks, one of which has odd length;
repeating this operation ends at an odd cycle. A loopless graph has no
closed walk of length one. Thus admissibility also excludes closed walks
of lengths three and five, even when vertices repeat.

Let $H$ have vertex set $[m]=\{1,\ldots,m\}$ and adjacency matrix $A$.
A probability weight vector is $w=(w_i)_{i=1}^m$ with $w_i\ge0$ and
$\sum_iw_i=1$. Unless stated otherwise, zero-weight vertices are deleted.
For positive weights put $W=\diag(w)$, $d=Aw$, and
\[
 \ip fg=\sum_iw_if(i)g(i),\qquad
 (Tf)(i)=\sum_j A_{ij}w_j f(j),\qquad (Df)(i)=d_i f(i).
\]
The operators $T$ and $\mathcal Q=D+T$ are self-adjoint on the real
Hilbert space $L^2(w)=\mathbb R^m$ with this inner product. The map
$f\mapsto W^{1/2}f$ is an isometry onto Euclidean space, under which
$\mathcal Q$ becomes
\[
 Q(w)=\diag(d)+W^{1/2}AW^{1/2}.
\]
Write $F_H(w)$ for its least eigenvalue. Its quadratic form is
\begin{equation}\label{eq:energy}
 \ip f{\mathcal Q f}
 =\frac12\sum_{i,j} A_{ij}w_iw_j(f(i)+f(j))^2.
\end{equation}
In particular, $F_H(w)\ge0$. At uniform weights,
$F_H(\one/m)=q_{\min}(H)/m$, where $q_{\min}(H)$ is the least eigenvalue
of the usual signless Laplacian of $H$. Matrix inequalities and trace
identities below are over the reals; the Rayleigh principle and positive
semidefinite Gram factorizations are used in their usual finite-dimensional
form; see \cite{HornJohnson}.

Let
\[
 \mathcal E_m=\{X\in\mathbb R^{m\times m}:X=X^{\mathsf T},\ X\succeq0,
                     \ X_{ii}=1\ (i\in[m])\}
\]
be the set of correlation matrices, and define
\begin{equation}\label{eq:S}
 S_H(w)=\min_{X\in\mathcal E_m}
       \sum_{i,j} A_{ij}w_iw_j(1+X_{ij}).
\end{equation}
All sums over $i,j$ are ordered sums. The set $\mathcal E_m$ is compact:
it is closed, and its two-by-two principal minors give $|X_{ij}|\le1$.
Consequently the minimum is attained and $S_H$ is continuous on the closed
probability simplex. The same formula defines $S_H$ for arbitrary positive
vectors $w$, without the normalization $\sum_iw_i=1$.

This is the unit-vector semidefinite formulation associated with the
Max-Cut relaxation of Goemans and Williamson \cite{GoemansWilliamson}.
Precisely, if $H$ is unweighted and
\[
 \operatorname{SDPcut}(H)
 =\max_{X\in\mathcal E_m}\frac12\sum_{\{i,j\}\in E(H)}(1-X_{ij}),
\]
then $S_H(\one/m)=4(|E(H)|-\operatorname{SDPcut}(H))/m^2$.
No rounding theorem is used here.

\begin{lemma}\label{lem:duality}
For every real symmetric matrix $C$ of order $m$, the minimum
$p=\min_{X\in\mathcal E_m}\tr(CX)$ is attained, and there is
$y\in\mathbb R^m$ such that
\[
 C-\diag(y)\succeq0,\qquad \sum_i y_i=p.
\]
For every minimizing $X$ and every such $y$,
$(C-\diag(y))X=0$ and $y_i=(CX)_{ii}$. In particular, the maximizing
dual vector $y$ is unique.
\end{lemma}
\begin{proof}
We include the duality argument to specify the precise optimization fact
needed later; it is also a special case of semidefinite strong duality
and complementary slackness \cite[Chapter~5]{BoydVandenberghe}.
For $b\in[0,\infty)^m$ define
\[
 \phi(b)=\min\{\tr(CZ):Z\succeq0,\ \diag(Z)=b\}.
\]
Every feasible $Z$ has the form
$\diag(\sqrt b)X\diag(\sqrt b)$ with $X\in\mathcal E_m$.
For a zero coordinate of $b$, the corresponding row of $Z$ is zero,
and a correlation matrix on its positive support extends by an identity
block. This proves the assertion also at the boundary. Compactness of
$\mathcal E_m$ now shows that $\phi$ is finite and continuous on the
nonnegative orthant. It is convex, because convex combinations of feasible
matrices are feasible for the corresponding combinations of diagonals.

The closed epigraph of $\phi$ has a supporting hyperplane at
$(\one,\phi(\one))$. Since $\one$ is interior to its domain and $\phi$
is locally bounded there, the coefficient of the vertical coordinate
in this hyperplane is nonzero. Normalizing it gives a vector $y$ with
\[
 \phi(b)\ge\phi(\one)+y\cdot(b-\one)\quad(b\ge0).
\]
Here only the finite-dimensional supporting-hyperplane separation theorem
is used. The identity $\phi(t\one)=t\phi(\one)$ for $t>0$, applied for
$t$ on both sides of $1$, yields $y\cdot\one=\phi(\one)=p$.
Thus $\tr(CZ)\ge y\cdot\diag(Z)$ for every $Z\succeq0$.
Taking $Z=zz^{\mathsf T}$ for arbitrary $z$ proves
$C-\diag(y)\succeq0$.

If $X$ is minimizing, the two positive semidefinite matrices
$P=C-\diag(y)$ and $X$ have $\tr(PX)=0$.
Since this trace is the squared Frobenius norm of $P^{1/2}X^{1/2}$,
we have $PX=0$. Its $i$th diagonal entry gives
$(CX)_{ii}-y_iX_{ii}=0$, hence $y_i=(CX)_{ii}$.
Fixing one minimizing $X$ determines every optimal dual vector by this
formula, proving uniqueness.
\end{proof}

\begin{lemma}\label{lem:differentiable}
On the positive orthant, $S_H$ is differentiable. If $X$ minimizes
\eqref{eq:S}, then
\begin{equation}\label{eq:gradient}
 \frac{\partial S_H}{\partial w_i}
 =2d_i+2\sum_j A_{ij}w_jX_{ij}.
\end{equation}
The right-hand side is the same for all minimizing matrices $X$.
\end{lemma}
\begin{proof}
Put $C=WAW$. The part of \eqref{eq:S} that depends on $X$ is
$\tr(CX)$. By Lemma~\ref{lem:duality}, all minimizing matrices have the
same values $(CX)_{ii}=y_i$. The gradient of the objective for a fixed
$X$ is $2d_i+2(CX)_{ii}/w_i$, proving that all active gradients coincide.

For completeness, this equality of gradients implies differentiability
without a differentiability assumption on the optimizer. Denote the
objective by $g(w,X)$ and its common active gradient by $v$.
For a sufficiently small vector $h$, choose an optimizer $X_h$ at $w+h$.
Compactness and continuity imply that every limit point of $X_h$ as
$h\to0$ is an optimizer at $w$. Therefore
$\nabla_w g(w,X_h)=v+o(1)$, uniformly over these choices of optimizers.
Otherwise a sequence violating this assertion would have a convergent
subsequence contradicting equality of the active gradients.
The polynomial Taylor remainder for $g(w+h,X)$ is $O(\|h\|^2)$ uniformly
on the compact set $\mathcal E_m$. Using a fixed optimizer at $w$ gives
an upper bound $S_H(w+h)\le S_H(w)+v\cdot h+O(\|h\|^2)$.
Using $g(w,X_h)\ge S_H(w)$ gives the reverse bound with error
$o(\|h\|)$. Together these prove the assertion.
\end{proof}

\begin{theorem}[Weighted extremal reduction]\label{thm:core}
For every finite simple graph $H$,
\[
 \max_{w} F_H(w)=\max_w S_H(w),
\]
where $w$ ranges over probability vectors and $F_H(w)$ is evaluated on
the positive support of $w$. At a maximizing vector for $S_H$, after
zero-weight vertices are deleted, there are positive weights $w$, a
number $q=F_H(w)=S_H(w)$, and a correlation matrix $X$ such that
\begin{equation}\label{eq:core}
 Q(w)\succeq qI,\qquad
 E_{ij}=A_{ij}(1+X_{ij})\ge0,\qquad Ew=q\one.
\end{equation}
In particular, for every unweighted $H$ such a weighted induced subgraph
has $q\ge q_{\min}(H)/|V(H)|$.
\end{theorem}
\begin{proof}
First $F_H(w)\le S_H(w)$ for every probability vector. Indeed, for any
$X\in\mathcal E_m$, the matrix $R=W^{1/2}XW^{1/2}$ is positive
semidefinite with trace one, and
\[
 \tr(Q(w)R)=\sum_{i,j}A_{ij}w_iw_j(1+X_{ij}).
\]
The Rayleigh principle gives $F_H(w)\le\tr(Q(w)R)$, and minimization
proves the claim. This argument applies on the positive support when
some weights are zero.

Continuity gives a maximizing vector $w$ for $S_H$. Restriction to its
positive support changes neither its objective nor its maximality on
that face: every correlation matrix on the support extends by an identity
block. We may therefore assume $w_i>0$ and work at an interior maximum
on its probability simplex. Lemma~\ref{lem:differentiable} and the
feasible directions $e_i-e_j$ imply that all partial derivatives have a
common value $\gamma$. Multiplying \eqref{eq:gradient} by $w_i$ and
summing shows $\gamma=2S_H(w)$. Put $q=S_H(w)$.
Lemma~\ref{lem:duality} gives
\[
 y_i=w_i(q-d_i),\qquad
 C-\diag(y)=W^{1/2}(Q(w)-qI)W^{1/2}\succeq0.
\]
Invertibility of $W^{1/2}$ implies $Q(w)\succeq qI$, so
$F_H(w)\ge q$. Combined with $F_H(w)\le S_H(w)=q$, this proves equality.
It also proves equality of the two maxima, without requiring continuity
of $F_H$ across faces of the simplex.
Finally, \eqref{eq:gradient} with common value $2q$ gives $Ew=q\one$.
The inequality $E_{ij}\ge0$ follows from $|X_{ij}|\le1$.
\end{proof}

\section{Independent supports at an extremal weight vector}
The next argument adapts the weighted edge counting in
Abiad, Taranchuk and van Veluw \cite[Lemma~9]{AbiadTaranchukVanVeluw}.
Their statement uses squared Perron-vector weights of an adjacency
matrix. Here the symmetric flow $w_iw_jE_{ij}$ supplied by
\eqref{eq:core} has marginals $qw_i$, so the same counting argument
applies without assuming ordinary degree regularity or connectedness.

\begin{lemma}\label{lem:independent}
Suppose $w>0$, $\sum_iw_i=1$, $q>0$, and a symmetric nonnegative matrix
$E$ is supported on the edges of $H$ and satisfies $Ew=q\one$.
For every independent set $I$ of $H$,
\[
 w(I)\le w(N_H(I))\le1-w(I),\qquad w(I)\le\tfrac12.
\]
Here $w(S)=\sum_{i\in S}w_i$ and $N_H(I)$ is the union of the
neighborhoods of vertices in $I$.
\end{lemma}
\begin{proof}
Writing $J=N_H(I)$, symmetry and nonnegativity give
\[
 qw(I)=\sum_{i\in I,j\in J}w_iw_jE_{ij}
 \le\sum_{j\in J,i\in[m]}w_jw_iE_{ji}=qw(J).
\]
Since $I$ is independent, $I\cap J=\varnothing$ and $w(J)\le1-w(I)$.
Division by $q>0$ proves both conclusions.
\end{proof}

For an admissible graph let $N_v=N_H(v)$ and put
\[P_v=\{x:\text{there is a walk of length two from $v$ to $x$}\}.\]
The set $P_v$ includes $v$ whenever $v$ has a neighbor. The sets $N_v$
and $P_v$ are disjoint and independent: an intersection gives a closed
walk of length three, an edge inside $N_v$ gives a triangle, and an edge
inside $P_v$ gives a closed walk of length five. Also $N_H(N_v)=P_v$.
Consequently at a core from Theorem~\ref{thm:core} with $q>0$,
\begin{equation}\label{eq:masses}
 q\le d_v=w(N_v)\le p_v:=w(P_v)\le\tfrac12.
\end{equation}
The first inequality is the diagonal-entry consequence of $Q(w)\succeq qI$;
the other inequalities follow from Lemma~\ref{lem:independent}.
These restrictions concern an extremal weighted induced subgraph, not
arbitrary weights on the original graph.

\section{A density restriction from explicit unit vectors}
\begin{proposition}\label{prop:density}
For every admissible graph with probability weights, put
$a=\sum_{i,j}A_{ij}w_iw_j$. For every $1<u\le2$,
\begin{equation}\label{eq:density}
 S_H(w)\le f_u(a):=(1-2/u)a+
                 \frac{(1+2/u)a}{1+u^3(u+2)a}.
\end{equation}
\end{proposition}
\begin{proof}
We construct unit vectors from the disjoint neighborhood classes, then
bound their total edge energy using only $a$. Put
\[
 s=u+1,\quad R=u^2+u-1,\quad A_0=R^2-1,\quad B_0=s^2-1,
 \quad k=A_0+B_0=u^3(u+2).
\]
Both $A_0$ and $B_0$ are positive. For each vertex $i$, define a vector
$f_i\in L^2(w)$ with values $-R$ on $N_i$, $s$ on $P_i$, and $-1$
elsewhere. Its squared norm is
$Z_i=1+A_0d_i+B_0p_i\ge1$.
If $ij$ is an edge, then
\[
 N_i\subseteq P_j,\quad N_j\subseteq P_i,\quad
 N_i\cap N_j=P_i\cap P_j=\varnothing.
\]
The final intersection would produce a closed walk of length five;
the other assertions follow from a walk of length two or from the
absence of triangles. Summing the coordinate products over
$N_i,N_j,P_i\setminus N_j,P_j\setminus N_i$ and their complement gives
\[
 \ip{f_i}{f_j}
 =1-s(R-1)(d_i+d_j)-(s+1)(p_i+p_j)
 =1+2/u-(Z_i+Z_j)/u.
\]
For the last equality use $A_0/u=s(R-1)$ and $B_0/u=s+1$.
The vectors $f_i/\sqrt{Z_i}$ have a feasible correlation matrix.
The arithmetic--geometric mean inequality therefore bounds their
edge contribution by
\[
 1+\frac{\ip{f_i}{f_j}}{\sqrt{Z_iZ_j}}
 \le1-2/u+\frac{1+2/u}{\sqrt{Z_iZ_j}}.
\]
On an edge, $p_i\ge d_j$ and $p_j\ge d_i$, whence
\begin{align*}
 Z_iZ_j&\ge(1+A_0d_i+B_0d_j)(1+A_0d_j+B_0d_i)\\
 &\ge(1+kd_i)(1+kd_j).
\end{align*}
The difference in the second inequality is $A_0B_0(d_i-d_j)^2$.
Applying the arithmetic--geometric mean inequality to reciprocals and
then summing the ordered edge weights gives
\[
 \sum_{i,j}\frac{A_{ij}w_iw_j}{\sqrt{Z_iZ_j}}
 \le\sum_i\frac{w_i d_i}{1+kd_i}
 \le\frac{a}{1+ka}.
\]
The last step is Jensen's inequality for the concave function
$t\mapsto t/(1+kt)$ on $[0,\infty)$. Substitution in the preceding
edge-energy estimate proves \eqref{eq:density}.
\end{proof}

\begin{corollary}\label{cor:interval}
At an admissible weighted core with $q\ge1/30$, the ordered edge density
satisfies
\[
 \frac1{28}\le a<\frac{77}{200}.
\]
\end{corollary}
\begin{proof}
Since $q=S_H(w)$, Proposition~\ref{prop:density} at $u=2$ gives
$q\le2a/(1+32a)$. Thus $q\ge1/30$ implies $1+32a\le60a$.
For $u=31/20$, direct rational evaluation gives
\[
 f_u(77/200)=\frac{1287125609}{38973479400}<\frac1{30},\qquad
 f'_u(77/200)=-\frac{8679216829741951}{37973302413555609}<0.
\]
The first strict inequality has difference
$11990371/38973479400$. Differentiating \eqref{eq:density} gives
$f''_u(a)=-2k(1+2/u)/(1+ka)^3<0$. Hence $f'_u$ stays negative to the
right of $77/200$ and $f_u(a)<1/30$ throughout that range, contradicting
$q\le f_u(a)$ if $a\ge77/200$.
\end{proof}

\section{Exact finite sampling, including repeated classes}
We use a finite form of the averaging and positive-square principles
underlying flag algebras \cite{Razborov}; spectral rooted inequalities
in the present problem also appear in Zhou \cite{Zhou}. The following
argument establishes the identities directly, without a limiting graph
sequence or a distinctness assumption on the sampled base vertices.

Fix a positive integer $t$. Independently sample $X_1,\ldots,X_t$ from
the vertices of $(H,w)$. On the distinct formal positions $[t]$ put an
edge $ij$ exactly when $A_{X_iX_j}=1$. Denote the resulting random simple
graph by $J_t$. If two sampled classes coincide, their formal positions
are still different and are nonadjacent. An odd cycle of length three
or five in $J_t$ would give an odd closed walk of the same length in
$H$. Thus $J_t$ is admissible whenever $H$ is admissible.

\begin{lemma}\label{lem:sampling}
Let $\mathcal H_t$ contain one representative of every admissible
isomorphism class of order $t$, and let $y_J=\Pr(J_t\cong J)$.
For any real function $\Psi$ of a labeled simple graph on $[t]$,
\begin{equation}\label{eq:expansion}
 \E\Psi(J_t)=\sum_{J\in\mathcal H_t}y_J\,
                 \frac1{t!}\sum_{\pi\in S_t}\Psi(J^\pi),
 \qquad y_J\ge0,\quad\sum_Jy_J=1.
\end{equation}
Here $J^\pi$ is the adjacency matrix of $J$ pulled back along the
bijection $\pi$ from the formal positions to its vertices.
\end{lemma}
\begin{proof}
The law of $(X_1,\ldots,X_t)$ is invariant under all permutations of its
positions. Conditional on an unlabeled isomorphism class of positive
probability, all labeled realizations are therefore equally likely.
Every labeled realization occurs exactly $|\operatorname{Aut}(J)|$
times in the sum over $S_t$. Conditional averaging proves
\eqref{eq:expansion}; classes of probability zero contribute zero.
\end{proof}

For a graph $F$ on at most $t$ formal vertices, define its weighted
homomorphism density to be the expectation of the product of its required
edge indicators. Isolated vertices have no effect on this expectation.
Padding $F$ to order $t$, Lemma~\ref{lem:sampling} gives its coefficient
on $J$ as the number of edge-preserving bijections from the padded $F$
to $J$, divided by $t!$. Nonedges impose no conditions in this statement.
Products of required edge and required nonedge indicators have the same
averaging formula, and describe induced flags.

To spell out positivity, fix a labeled root graph on $k$ positions and a
finite collection of rooted induced flags with $s$ free positions.
Conditional on the root classes, let $p$ be the vector of the corresponding
flag probabilities, taking $p=0$ when the root type is wrong. Sampling two
independent free groups gives the matrix $\E(pp^{\mathsf T})\succeq0$ on
$k+2s$ formal positions. The independence is conditional on the classes,
and remains true when sampled classes in different groups coincide.

For the spectral version, conditional on root classes let $z(v,x)$ be a
vector of real functions of an output class $x$; the parameter $v$ denotes
the entire sampled root tuple. If $Q(w)\succeq rI$, then
\begin{equation}\label{eq:rayleigh-block}
 M_{ij}=\E_v\bigl[\ip{z_i(v,\cdot)}{\mathcal Qz_j(v,\cdot)}
                  -r\ip{z_i(v,\cdot)}{z_j(v,\cdot)}\bigr],\qquad M\succeq0.
\end{equation}
Indeed, contraction with a real vector is the Rayleigh inequality for its
linear combination of the coordinates, averaged over roots. The scalar
energy is exactly \eqref{eq:energy}, with two independent output classes.
An output class may equal a root class; the function need not vanish there.
If these functions are conditional flag probabilities or rooted
homomorphism densities, independent private samples expand their products
into indicators on distinct formal positions, so
Lemma~\ref{lem:sampling} applies exactly.

Coefficients of smaller order lift without approximation. If $b(F)/s!$
is an order-$s$ coefficient and $s\le t$, its order-$t$ numerator is
\begin{equation}\label{eq:lift}
 (t-s)!\sum_{\substack{U\subseteq V(J)\\|U|=s}} b(J[U]).
\end{equation}
To verify the formula, average over a uniformly chosen $s$-subset of the
$t$ formal positions. Its classes still have the original independent
law, and $t!/\bigl(\binom ts s!\bigr)=(t-s)!$.
This is a statement about positions, not an injective sample of base
classes.

\section{One positive semidefinite interval relaxation}
\begin{lemma}\label{lem:relax}
Let $a\le b$ be real numbers. Suppose symmetric matrices, possibly
depending on the same weighted graph, satisfy
$M=M_0+aH\succeq0$ and $H\succeq0$. Then
\[
 M_0+bH=M+(b-a)H\succeq0.
\]
Moreover, for every $X\succeq0$,
\[
 \tr\bigl(X(M_0+bH)\bigr)=\tr(XM)+(b-a)\tr(XH)\ge0.
\]
\end{lemma}
\begin{proof}
The first assertion is the sum of two positive semidefinite matrices.
For the second, $\tr(XH)=\tr(X^{1/2}HX^{1/2})\ge0$, and the same
argument applies to $M$.
\end{proof}
This lemma permits either of two identical presentations: use the relaxed
matrix directly, or use its actual Rayleigh matrix together with a
nonnegative upper-density multiplier. The latter has order nine in the
applications below, whereas the former uses patterns of order at most
eight. There is no change in the underlying inequality.

\subsection{Root-centered walk kernels}
Continue with the weighted operators from Section~\ref{sec:weighted}. Write
$g_j=T^j\one$ for $j\ge0$, $m_j=\ip{\one}{T^j\one}$, and $a=m_1$.
Self-adjointness gives $\ip{g_i}{g_j}=m_{i+j}$.
For $k\ge1$ let $t_k(v,x)$ be the kernel of $T^k$ relative to $w$:
$(T^kf)(v)=\sum_x w_x t_k(v,x)f(x)$.
Put $h_k(v,x)=t_k(v,x)-g_k(v)$; its weighted mean in $x$ is zero.
Consider the seven functions of the output $x$, indexed by a root $v$,
\[
 g_0(v),g_1(v),g_2(v),g_3(v),h_1(v,x),h_2(v,x),h_3(v,x).
\]
Let $B,K$ be their root-averaged norm and $\mathcal Q$-energy matrices,
as in \eqref{eq:rayleigh-block}. Index the first group by $i,j\in\{0,1,2,3\}$
and the second by $k,l\in\{1,2,3\}$. Their entries are
\begin{align}
 B_{ij}&=m_{i+j}, & K_{ij}&=2a m_{i+j},\nonumber\\
 B_{ik}&=0, & K_{ik}&=2m_{i+k+1}-2a m_{i+k},\label{eq:centered-matrices}\\
 B_{kl}&=\tr(T^{k+l})-m_{k+l}, &
 K_{kl}&=\tr(DT^{k+l})+\tr(T^{k+l+1})-4m_{k+l+1}+2a m_{k+l}.\nonumber
\end{align}
For the first row use $\ip\one{\mathcal Q\one}=2a$ and
$\ip{g_i}{g_j}=m_{i+j}$. The second row follows from the zero output
mean and $\mathcal Q\one=2d$: specifically,
$\ip\one{\mathcal Q h_k(v,\cdot)}=2g_{k+1}(v)-2ag_k(v)$.
For the final row let $\Pi=\one\otimes\one$ be the orthogonal projection
onto the constants. The kernel operator of $h_k$ is $T^k(I-\Pi)$.
Cyclicity of trace gives
\[
 B_{kl}=\tr((I-\Pi)T^{k+l}),\qquad
 K_{kl}=\tr((I-\Pi)\mathcal Q(I-\Pi)T^{k+l}).
\]
Expanding the second expression, each of its two mixed terms is
$2m_{k+l+1}$, since $\mathcal Q\one=2T\one$; its final term is
$2a m_{k+l}$. This proves all the stated entries.

In \eqref{eq:centered-matrices}, the coefficient of $2a$ in $K$ is
\[
 G=\E_v\,\xi(v)\xi(v)^{\mathsf T}\succeq0,\qquad
 \xi(v)=(g_0(v),g_1(v),g_2(v),g_3(v),-g_1(v),-g_2(v),-g_3(v)).
\]
Thus replacing $a$ by an upper endpoint $b$ adds precisely
$2(b-a)G$ to $K-rB$. Lemma~\ref{lem:relax} proves the resulting
matrix inequality whenever $Q(w)\succeq rI$ and $a\le b$.
The three-function family $(h_1,h_2,h_3)$ and the four-function family
$(g_0,h_1,h_2,h_3)$ are principal submatrices of the same construction.
This covers all three sizes without a separate positivity argument.

The moments $m_j$ are densities of paths on $j+1$ vertices.
The traces $\tr(T^s)$ and $\tr(DT^s)$ are densities of a cycle and a
cycle with an attached leaf; for $s=2$ the repeated edge reduces these
to the one-edge graph and the three-vertex path. The exact products
$a m_6$ use nine formal positions. Replacing $a$ by a fixed upper
endpoint leaves only patterns on at most eight positions. The explicit
Rayleigh-plus-localizer interpretation above nevertheless expresses the
same relaxed inequality exactly on the order-nine catalog.

\subsection{Adding one root-only cubic feature}
Let $z_F(v,x)$ range over all two-rooted admissible graphs $F$ on four
formal vertices, with roots $v,x$ and two private sampled classes;
$z_F$ is the expectation of the product of their edge indicators.
There are $25$ such features up to permutations of the private vertices.
Indeed, inclusion--exclusion on the four possible triangles gives
$64-4\cdot8+6\cdot2-4+1=41$ admissible labeled graphs on four vertices.
Exactly nine are fixed by swapping the private vertices: two have the
private edge, four have neither the private nor the root edge, and three
have the root edge but not the private edge. The orbit count is therefore
$(41+9)/2=25$.
Append the root-only function $g_3(v)=T^3\one(v)$, constant in $x$.
The norm and energy matrices of these $26$ functions satisfy
$K-rB\succeq0$ whenever $Q(w)\succeq rI$.

All entries involving the original features use at most eight positions.
For a mixed entry, the four-vertex feature and the four-vertex rooted path
representing $g_3$ share their root, using at most seven positions; an
energy term adds at most one further position. The appended diagonal is
\[
 B_{26,26}=m_6,\qquad K_{26,26}=2a m_6.
\]
It is the only potentially nine-position entry. Replacing this energy
diagonal by $2b m_6$ adds
$2(b-a)m_6 e_{26}e_{26}^{\mathsf T}\succeq0$, because
$m_6=\|T^3\one\|_w^2\ge0$. Again this is exactly
Lemma~\ref{lem:relax}, and its contribution to a Gram contraction can
instead be treated as an upper-density localizer. No regularity of the
graph or equality of vertex weights is needed.

\section{The coefficient criterion}
\begin{proposition}[Coefficient criterion]\label{prop:certificate}
Let $r\ge1/30$, let $[\ell,b]$ be a closed interval, and let $t$ be a
positive integer. Suppose $\Phi(H,w)\ge0$ for every admissible core from
Theorem~\ref{thm:core} satisfying $q\ge r$ and $\ell\le a\le b$.
Suppose further that exact sampling on $t$ formal positions gives
\[
 \Phi(H,w)=\sum_{J\in\mathcal H_t}\gamma_J y_J,
 \qquad \gamma_J<0\quad(J\in\mathcal H_t).
\]
Then no such core has density in $[\ell,b]$.
If finitely many intervals with such certificates cover
$[1/28,77/200]$, then every nonempty admissible graph $G$ satisfies
$q_{\min}(G)<r|V(G)|$.
\end{proposition}
\begin{proof}
For a core in the stated interval, nonnegativity gives $\Phi\ge0$.
Lemma~\ref{lem:sampling} gives $y_J\ge0$ with sum one, so the displayed
expansion gives $\Phi\le\max_J\gamma_J<0$, a contradiction.
If an unweighted graph violated the final conclusion,
Theorem~\ref{thm:core} would provide an admissible core with $q\ge r$.
Corollary~\ref{cor:interval} places its density in the required covered
interval, where one of the assumed certificates gives the contradiction.
\end{proof}
Typical terms in $\Phi$ are trace pairings of positive semidefinite
matrices with Gram factors, and nonnegative scalar or matrix multiples
of $a-\ell$, $b-a$, or $(a-\ell)(b-a)$. The proposition requires both
an exact coefficient identity and complete interval coverage. Verifying
a single proper subinterval establishes only its conditional conclusion.

\section{Coordinates and positive matrices}\label{sec:matrices}
We now specify the matrix inequalities whose nonnegative trace pairings
enter Proposition~\ref{prop:certificate}. Throughout this section,
$(H,w)$ is an admissible core from Theorem~\ref{thm:core},
$q=F_H(w)>0$, and $q\ge r$. In particular,
\[
 \mathcal Q\succeq rI,\qquad r\le d_v\le\tfrac12,
 \qquad w(N_v),w(P_v)\le\tfrac12.
\]
An interval certificate also assumes $\ell\le a\le b$, where
$a=\ip\one{T\one}$. All samples mentioned below are independent with
law $w$, except for positions explicitly identified as shared. Distinct
formal positions are not required to have distinct sampled classes.

\subsection{A fixed enumeration convention}\label{subsec:coordinates}
For a graph $F$ on the formal positions $\{0,\ldots,n-1\}$, order the
pairs $(i,j)$ with $i<j$ lexicographically and assign them indices
$e=0,\ldots,\binom n2-1$. Its integer code is
\[
 \operatorname{code}(F)=\sum_{e=0}^{\binom n2-1}2^e
                 \one_{\{\text{the pair indexed by }e\text{ is an edge}\}}.
\]
A \emph{root type} on $k$ positions is an admissible graph whose code is
minimum over all permutations of those $k$ positions. Fix such a type
$\tau$. A rooted induced flag with $s$ private positions is an admissible
graph on $k+s$ positions restricting to $\tau$ on $0,\ldots,k-1$.
Its representative is the minimum code under permutations of the private
positions $k,\ldots,k+s-1$, with every root fixed individually.
The coordinate list $\mathcal F(\tau,s)$ consists of these representatives
in increasing code order. It is obtained by enumerating the
$2^{\binom{k+s}{2}-\binom k2}$ choices of the remaining edges,
rejecting inadmissible choices, and taking these minima.

This convention labels roots even when the root graph has automorphisms.
A flag coordinate records an isomorphism class only with respect to its
private positions; no division by a root automorphism group is implicit.
All factors in a coefficient certificate refer to the full coordinates
so defined. A factor may have fewer columns than rows, without imposing
any rank condition on the positive matrix it multiplies.

\subsection{Ordinary flags and one-output spectral flags}
For an ordered root tuple $R=(R_0,\ldots,R_{k-1})$, let
$\iota_\tau(R)$ be the indicator that its induced graph on the $k$ formal
positions is exactly $\tau$. For $F\in\mathcal F(\tau,s)$ define
\[
 p_F(R)=\iota_\tau(R)\Pr\bigl((R,Y_1,\ldots,Y_s)
                       \text{ induces the rooted flag }F\mid R\bigr).
\]
Here $Y_1,\ldots,Y_s$ are private samples. Conditional independence of
two such groups gives the ordinary matrix
\begin{equation}\label{eq:ordinary-matrix}
 O_{\tau,s}=\E_R\bigl[p(R)p(R)^{\mathsf T}\bigr]\succeq0.
\end{equation}
Its entries use $k+2s$ formal positions. The possible ordinary blocks
appearing in the present certificates are the following; a row referring
to all types means all admissible root types of that order.
\[
\begin{array}{c|c|c|l}
 k&s&k+2s&\text{root types and coordinate dimensions}\\\hline
 1&2&5&\text{one type, dimension }5\\
 3&1&5&\text{three types, dimensions }8,6,5\\
 1&3&7&\text{one type, dimension }12\\
 3&2&7&\text{three types, dimensions }50,31,23\\
 5&1&7&\text{all thirteen types}\\
 1&4&9&\text{one type, dimension }34\\
 3&3&9&\text{three types, dimensions }293,158,106\\
 5&2&9&\text{all thirteen types}\\
 7&1&9&3K_2\cup K_1,\text{ dimension }54
\end{array}
\]
The five-position matrices in the first two rows occur multiplied by
density localizers specified below. The three root types of order three
have codes $0,1,3$, namely the edgeless graph, one edge, and a path of
length two. The displayed seven-root type has code $2320$; its one-output
flags choose at most one endpoint of each matching edge and may choose
the isolated root, giving $3^3\cdot2=54$ coordinates. The other dimensions
are determined by the explicit finite enumeration in
Section~\ref{subsec:coordinates}; they are not assumptions in a positivity
argument.

For spectral flags take $s=1$ and let $e(R,x)$ be the vector with a one
in the flag coordinate induced by the output class $x$, multiplied by
$\iota_\tau(R)$. Thus it is zero for a wrong root type. Set
\begin{align}
 B_\tau&=\E_{R,x}\,e(R,x)e(R,x)^{\mathsf T},\nonumber\\
 K_\tau&=\frac12\E_{R,x,y}A_{xy}
       (e(R,x)+e(R,y))(e(R,x)+e(R,y))^{\mathsf T}.\label{eq:spectral-flags}
\end{align}
The Rayleigh principle gives $K_\tau-rB_\tau\succeq0$, conditional on
$R$ and then averaged. Both matrices have expansions on $k+2$ positions;
for $B_\tau$ the second output position is unused. Equivalently its
integrand can be symmetrized as
$(e(R,x)e(R,x)^{\mathsf T}+e(R,y)e(R,y)^{\mathsf T})/2$.
This convention fixes the factors of two in the integer coefficients.
The certificates use $k=3,5,6$; the same definition is valid for $k=7$
within the nine-position bound. The three-root spectral blocks occur
with quadratic density localization. The five-root and six-root blocks
use all admissible types of the relevant order. No value of $e(R,x)$
is suppressed merely because $x$ equals one of the root classes.

\subsection{Rooted homomorphism Rayleigh matrices}\label{subsec:hom-rayleigh}
The preceding spectral construction extends to arbitrary rooted
homomorphism features. Fix $k$ parameter-root positions, one output
position, and $s$ private positions. A feature is the conditional
expectation of a product of required edge indicators, with the parameter
roots and output held fixed and the private classes sampled independently.
One may also multiply every feature by an induced root-type indicator.
Unlike an induced flag, such a product imposes no conditions on other
edges. For a feature vector $z(R,x)$ define
\begin{align}
 B_{ij}&=\E_R\ip{z_i(R,\cdot)}{z_j(R,\cdot)},\nonumber\\
 K_{ij}&=\E_R\ip{z_i(R,\cdot)}{\mathcal Q z_j(R,\cdot)}.
                                                        \label{eq:hom-BK}
\end{align}
Equation~\eqref{eq:rayleigh-block} gives $K-rB\succeq0$.
The norm entries use $k+1+2s$ positions. A degree-energy term adds a
private neighbor of the output; an adjacency-energy term uses two
outputs joined by an edge. Both energy terms use at most $k+2+2s$
positions. Fixed linear combinations of the features are allowed,
because they give a congruence of these matrices.

The principal family takes $(k,s)=(1,3)$: its two distinguished positions
are the parameter root $v=0$ and output $x=1$, and its private positions
are $2,3,4$. Enumerate every admissible graph on these five positions
and identify permutations of the three private positions, fixing $0,1$.
In increasing representative-code order this gives $89$ features
$z_F(v,x)$. This finite list is obtained by testing the $1024$ edge subsets
and all six private-position permutations. Isolated positions are
retained, so features depending on fewer classes are included.

There is a particularly direct coefficient construction. For two
features $F,G$, the $B$ entry identifies their parameter roots and their
outputs, while giving the two features disjoint private positions.
For the degree part of $K$, add an edge from the common output to one
new private position. For the adjacency part, identify only the parameter
roots and join the two output positions by an edge. These use at most
eight, nine, and nine positions, respectively. Repeated required edges
are retained only once, because $A_{uv}^2=A_{uv}$.

A conditional three-root family uses $(k,s)=(3,2)$. Its parameter roots
are positions $0,1,2$, its output is position $3$, and its private
positions are $4,5$. The root type has code $0,1$, or $3$. Each coordinate
is specified by a six-position graph code in the certificate, in the
order of its factor rows, and is the corresponding edge-product
expectation multiplied by $\iota_\tau(R)$. An arbitrary finite list of
such features is legitimate; no completeness of this list is needed for
positivity. The norm gluing uses eight positions and either energy
gluing uses nine. Required root edges are inserted once, while the
at most three forbidden root edges are imposed by expanding
$\prod_{ij\notin E(\tau)}(1-A_{R_iR_j})$. A factor initially given on
linear combinations of these coordinates can be expanded into their
original coordinates before it is stored; equation~\eqref{eq:hom-BK}
then applies without a separate projection argument.

The induced conditional version instead takes every admissible graph on
these same six positions with the prescribed three-root type. Canonicalize
only the swap of private positions $4,5$, keeping all four distinguished
positions fixed, and list the representatives in increasing code order.
This gives $772,407,268$ coordinates for root types $0,1,3$, respectively.
A coordinate is the conditional probability of the corresponding induced
six-position flag, given the parameter roots and output, multiplied by
$\iota_\tau(R)$. Equation~\eqref{eq:hom-BK} and its Rayleigh proof
apply to these probability functions directly. Two independent private
pairs give eight positions for their norm products and nine for their
energy products. The coefficients can therefore be reconstructed by
finite induced-flag sampling, without changing to a monomial basis.

Several smaller families are subfamilies or fixed linear combinations
of the $89$-coordinate family. The $25$ two-rooted four-position features are padded by
an isolated private position. Appending the root-only function
$T^3\one(v)$ gives the $26$-function family whose sole upper-endpoint
relaxation was proved after Lemma~\ref{lem:relax}. A $31$-function
family consists of these original $25$ features, followed by
\[
 d_v^3,\quad d_v(Td)(v),\quad T(d^2)(v),\quad T^3\one(v),\quad
 \E_{y,z,t} A_{vy}A_{yz}A_{zt}A_{tv},\quad c(v,x)^3.
\]
Here $c(v,x)=\E_y A_{vy}A_{xy}$.
The first five appended features are constant in the output $x$.
Their rooted four-position graphs have codes $7,13,25,26,30$ when the
single root is position zero. To place them in the two-rooted list,
map those four positions to $(0,2,3,4)$, leaving output position $1$
isolated. The final feature is $K_{2,3}$ with $\{0,1\}$ its part of
size two. These rules fix the order and normalization of every coordinate.

The seven uncentered functions
\[
 g_0(v),g_1(v),g_2(v),g_3(v),t_1(v,x),t_2(v,x),t_3(v,x)
\]
also form a subfamily of the same space. Their centered versions use
$h_j=t_j-g_j$ as in \eqref{eq:centered-matrices}. The exact nine-position
Rayleigh matrices and the three-, four-, and seven-dimensional
upper-endpoint relaxations are distinguished by their feature definitions;
none assumes regularity. Lemma~\ref{lem:relax} shows that each relaxed
matrix is an actual Rayleigh matrix plus an upper-density positive
semidefinite localizer.

\subsection{Degree and support localizers}\label{subsec:support}
We use the following elementary principles, also familiar as positive
moment matrices and localizers in polynomial optimization
\cite{Laurent}.
\begin{lemma}\label{lem:localizer}
If $u(R)\ge0$ and $f(R)$ is a finite real vector, then
$\E_R[u(R)f(R)f(R)^{\mathsf T}]\succeq0$.
If every function $z_i(R,\cdot)$ is supported on a set $S_R$ of weighted
mass at most $c>0$, then
\[
 \E_R\left[\E_x z(R,x)z(R,x)^{\mathsf T}
        -c^{-1}(\E_x z(R,x))(\E_x z(R,x))^{\mathsf T}\right]\succeq0.
\]
\end{lemma}
\begin{proof}
For the first statement, contraction with a vector is the expectation
of a nonnegative weight times a square. For the second, a linear
combination $h$ of the coordinates satisfies, for each $R$,
\[
 (\E_x h(R,x))^2
 =\bigl(\E_x\one_{S_R}(x)h(R,x)\bigr)^2
 \le w(S_R)\E_x h(R,x)^2\le c\E_x h(R,x)^2.
\]
This is Cauchy--Schwarz in $L^2(w)$. Averaging proves positivity of every
quadratic form of the stated matrix.
\end{proof}

Let $p(v)$ be the vector of the $12$ induced four-position flags with
one root, sampled on three private positions. Define
\[
 L_j=\E_v[d_v^j p(v)p(v)^{\mathsf T}]\qquad(j=0,1,2).
\]
The core inequalities \eqref{eq:masses} and
Lemma~\ref{lem:localizer} give all three degree constraints
\begin{equation}\label{eq:degree-localizers}
 \tfrac12L_0-L_1\succeq0,\qquad
 L_1-rL_0\succeq0,\qquad
 (r+\tfrac12)L_1-L_2-\tfrac r2L_0\succeq0.
\end{equation}
The last multiplier is $(d_v-r)(1/2-d_v)$.
The $L_0$ product has one root and two disjoint private triples, hence
seven positions. Each factor $d_v$ adds an independently sampled neighbor
of the root, so $L_1,L_2$ use eight and nine positions.

The same quadratic interval constraint applies to a three-root flag
vector $p(R)$ with two private positions. For a selected labeled root
$i$, use $u(R)=d_{R_i}$ and set $L_j=\E_R[u(R)^j p(R)p(R)^{\mathsf T}]$.
The norm product uses seven positions and the two added degree leaves
bring the order to nine. For the path root type with center $0$ and
leaves $1,2$, one may instead take
$u(R)=w(N_{R_1}\cup N_{R_2})$. On this root type,
$r\le d_{R_1}\le u(R)\le w(P_{R_0})\le1/2$.
The vector is zero for a wrong root type, so the quadratic outer product
is again positive semidefinite everywhere.

These entries can be counted by ordinary nine-position flags without
introducing new graph counts. Let $z(R)$ be the three-root flag vector
with three private positions. Define integer matrices $P,Q$ as follows.
For each coordinate of $z$, choose one of its three private positions as
a marked leaf and delete it; $P_{HF}$ counts choices yielding the
remaining two-private flag $F$. The entry $Q_{HF}$ counts only choices
where the marked leaf is adjacent to the selected root, or to at least
one of the two path leaves in the union version. Conditional
exchangeability and independence of the marked leaf from the other
two samples give
\[
 p=P^{\mathsf T}z/3,\qquad up=Q^{\mathsf T}z/3.
\]
Thus, writing $O=\E_Rzz^{\mathsf T}$,
\[
 L_0=P^{\mathsf T}OP/9,\quad
 L_1=(P^{\mathsf T}OQ+Q^{\mathsf T}OP)/18,\quad
 L_2=Q^{\mathsf T}OQ/9.
\]
These are exact conditional identities, including repeated sampled
classes. Substitution into the last matrix in
\eqref{eq:degree-localizers} fixes every normalization factor.

Within the $89$ homomorphism features, select those whose pattern
contains a two-edge path from position $0$ to position $1$.
There are $22$, and their functions vanish outside $P_v$.
Selecting instead the patterns containing edge $01$ gives $33$ features,
vanishing outside $N_v$. The finite selection rules, not the numerical
counts, define these coordinate lists. In either case
Lemma~\ref{lem:localizer} with $c=1/2$ gives the covariance constraint
\begin{equation}\label{eq:covariance}
 B^{\mathrm{sup}}-2R^{\mathrm{sup}}\succeq0,\qquad
 B^{\mathrm{sup}}=\E_{v,x}zz^{\mathsf T},\quad
 R^{\mathrm{sup}}=\E_v(\E_xz)(\E_xz)^{\mathsf T}.
\end{equation}
The $B^{\mathrm{sup}}$ gluing identifies both distinguished positions,
using at most eight positions. The $R^{\mathrm{sup}}$ gluing identifies
only the parameter root and uses at most nine. These constraints use
Lemma~\ref{lem:independent} at a core; they are not assertions for arbitrary
probability weights on an arbitrary admissible graph.

\subsection{Common-neighbor union constraints}\label{subsec:union}
For an ordered tuple of $k$ root classes $R$, put
\[
 c_R=\E_z\prod_{i=0}^{k-1}A_{R_i z},\qquad
 u_R=w\left(\bigcup_{i=0}^{k-1}N_{R_i}\right)
     =\E_y\left[1-\prod_{i=0}^{k-1}(1-A_{R_i y})\right].
\]
If $c_R>0$, there is a positive-weight class $z$ adjacent to every root.
Each $N_{R_i}$ is then contained in $P_z$. This independent set has
mass at most $1/2$, so $u_R\le1/2$. If $c_R=0$, the following product
vanishes. In all cases,
\begin{equation}\label{eq:union-scalar}
 c_R(1/2-u_R)\ge0.
\end{equation}
This reasoning allows repeated root classes. Multiplying
\eqref{eq:union-scalar} by any vector outer product and averaging in
$R$ gives another instance of Lemma~\ref{lem:localizer}.

For two roots $u,v$ one has
$c_R=c(u,v)$ and $u_R=d_u+d_v-c(u,v)$. Take as coordinate functions the
$25$ two-rooted four-position homomorphism features, and retain the $14$
whose pattern stays admissible after adding a common neighbor of the
two roots. The resulting matrix is
\begin{equation}\label{eq:common-cap}
 \E_{u,v}\bigl[c(u,v)(1/2-d_u-d_v+c(u,v))
                     z(u,v)z(u,v)^{\mathsf T}\bigr]\succeq0.
\end{equation}
A removed feature has zero contribution when a common neighbor exists:
otherwise its required edges and this neighbor would give a forbidden
odd closed walk. The retained subset is specified by the stated
admissibility test and increasing code order.
Two private pairs for the feature product, a common-neighbor witness,
and a union-test position use $2+2+2+1+1=8$ formal positions.

For three roots use instead the induced five-position flags with empty
root type and two private positions, as in
$\mathcal F(0,2)$ for $k=3$. Retain the flags that remain admissible
when one new vertex is made adjacent to all three roots. This retains
$44$ of the $50$ flags and defines the vector $p(R)$ in
\begin{equation}\label{eq:union-two}
 \E_R[c_R(1/2-u_R)p(R)p(R)^{\mathsf T}]\succeq0.
\end{equation}
Roots with a common neighbor are necessarily pairwise nonadjacent;
otherwise they form a triangle with that neighbor. Thus setting the
vector to zero for a nonempty root type discards no nonzero contribution.
The formal positions are the three roots, one common-neighbor witness,
one union-test position, and two disjoint private pairs, totaling nine.
As before, the omitted flags have zero contribution in the presence of
the witness. The same construction with a single private position works
for $k=3,4,5$ and has $k+4\le9$ positions, although
\eqref{eq:union-two} is the larger union-flag block needed here.

\subsection{Localizing in the global edge density}\label{subsec:density-localizers}
If a matrix $M\succeq0$ has an expansion on at most $s$ positions, then
on $\ell\le a\le b$ the matrices
\begin{equation}\label{eq:density-localizers}
 (a-\ell)M,\qquad (b-a)M,\qquad (a-\ell)(b-a)M
\end{equation}
are positive semidefinite. Multiplication by $a=t(K_2)$ adds two
independent positions and one required edge, disjoint from the positions
of the original expression. Multiplication by $a^2$ adds two such edges
on four new positions. Hence the linear localizers in
\eqref{eq:density-localizers} have order at most $s+2$, and the quadratic
one has order at most $s+4$.

For the linear localizers take the seven-position ordinary matrix
$O_{0,3}$ with one root or the Rayleigh matrix of the $25$ two-rooted
four-position homomorphism features. For the quadratic localizers take
the five-position ordinary matrices with $(k,s)=(1,2)$ or $(3,1)$,
or the one-output spectral matrices with three roots. All these products
have order at most nine. In particular, the Rayleigh entries include
$r$ before multiplication: the quadratic multiplier acts on $K-rB$,
not on $K$ alone.

The scalar constraints are
\[
 a-\ell,\quad b-a,\quad (a-\ell)(b-a),\quad
 (a-\ell)t(P_j),\quad(b-a)t(P_j)\quad(2\le j\le7),
\]
where $P_j$ denotes the path on $j$ vertices. The path densities are
nonnegative, and their products with $a$ are densities of the disjoint
union of a path and an edge. Thus these scalar constraints also use at
most nine positions. Every interval-dependent expression in this section
is a nonnegative scalar times a positive matrix, or the upper-endpoint
relaxation of Lemma~\ref{lem:relax}; no monotonicity of arbitrary matrix
entries is asserted.

\section{Finite coefficients and their exact verification}\label{sec:exact-certificate}
\subsection{Completeness of the host catalog}
The coefficient hosts are all admissible simple graphs on nine vertices,
up to isomorphism. Their completeness can be checked by the following
finite inductive algorithm. Start with the single empty graph of order
zero. Given a complete list of order $j$, add a new vertex with each of
the $2^j$ possible neighborhoods. Reject every extension with a triangle
or pentagon and identify isomorphic remaining graphs. Every admissible
$(j+1)$-vertex graph occurs: deleting any vertex produces a graph
isomorphic to an order-$j$ representative, and the deleted vertex's
neighborhood is among those tried. Thus induction proves completeness,
independently of any efficiency choices in isomorphism testing.

Admissibility can be tested without enumerating cycles: check for every
vertex that its neighborhood and its two-walk support are independent.
The absence of triangles and pentagons implies these conditions by the
closed-walk argument in Section~\ref{sec:weighted}. Conversely, a triangle violates the
first condition, and in a pentagon the two vertices at distance two from
any chosen cycle vertex are adjacent and violate the second.
Graph isomorphism is decided by finite backtracking over vertex
bijections, preserving all already exposed adjacency and nonadjacency
relations. Degree comparisons and interchangeable vertices can prune
this search but do not change its acceptance condition.

The resulting class counts, all reproduced by the standalone verifier,
are
\[
\begin{array}{c|rrrrrrrrrr}
 j&0&1&2&3&4&5&6&7&8&9\\\hline
 |\mathcal H_j|&1&1&2&3&7&13&35&89&306&1141.
\end{array}
\]
Consequently every graph sampled on nine formal positions in
Lemma~\ref{lem:sampling} belongs to exactly one of the $1141$ host
classes, regardless of the number of classes in the underlying weighted
graph.

\subsection{Reconstructing the coefficient identity}
Fix one interval $[\ell,b]$ and the threshold $r$.
For each chosen positive matrix $M_\alpha(H,w)$, the certificate provides
an integer factor $F_\alpha$ whose rows are its stated coordinates.
For a positive integer scale $s_0$, its positive semidefinite multiplier is
\[
 X_\alpha=s_0^{-2}F_\alpha F_\alpha^{\mathsf T}.
\]
A stored integer coordinate scale means that the corresponding row of
$F_\alpha$ is first multiplied by that integer; equivalently it can be
absorbed into the factor. This is just a diagonal congruence.
For each scalar constraint $g_\beta\ge0$, an integer $f_\beta$ specifies
the multiplier $s_0^{-2}f_\beta^2$. Thus the full expression is
\begin{equation}\label{eq:certificate-expression}
 \Phi(H,w)=\sum_\alpha\tr(X_\alpha M_\alpha(H,w))
            +s_0^{-2}\sum_\beta f_\beta^2g_\beta(H,w)\ge0.
\end{equation}
Positivity follows from the preceding lemmas and integer Gram
factorizations; it requires no floating-point eigenvalue tolerance.

Each matrix entry has been specified by products of edge and nonedge
indicators on at most nine positions. Pad unused positions and average
its defining indicator over all $9!$ bijections to a host graph $J$.
The result is its exact coefficient on $J$ in
Lemma~\ref{lem:sampling}. A factor $1-A_{uv}$ may equivalently be
expanded by inclusion--exclusion, leaving a signed sum of ordinary
homomorphism patterns. A pattern containing a triangle or pentagon has
zero density on an admissible graph, by the odd-closed-walk argument,
and may be omitted. Such a remaining pattern's numerator is the number of its
edge-preserving bijections to $J$. Flags impose their stated induced
conditions; homomorphism features impose only required edges.
The two constructions must not be interchanged.

These rules give an exact rational identity
\begin{equation}\label{eq:certificate-coefficients}
 \Phi(H,w)=\sum_{J\in\mathcal H_9}\gamma_J y_J.
\end{equation}
A common positive denominator $D$ clears the factors $s_0^2$, $9!$,
and the rational parameters appearing in the specified entries.
The stored integers $c_J$ represent $\gamma_J=c_J/D$.
The verification conditions are that the reconstructed fractions agree
with these fractions for every host and that every $c_J$ is strictly
negative. As $\sum_Jy_J=1$, strict negativity includes the equality case
$q=r$ and interval endpoints.

For an order-eight certificate, reconstruct its eight-position entries
first and apply \eqref{eq:lift}. In particular, if $c_F/D_8$ is its
coefficient on an eight-vertex host, its nine-position coefficient is
\[
 \frac{\sum_{v\in V(J)}c_{J-v}}{9D_8}.
\]
The upper-endpoint matrix definitions are retained in this lifting.
Alternatively, they can be written as actual nine-position Rayleigh
matrices and the upper-density localizers proved in
Lemma~\ref{lem:relax}. These are equal weighted expressions.

\subsection{Standalone verification and the interval requirement}
The ancillary proof data consists of a Python verifier, a host/count
data file, and one or more explicit JSON files containing integer
certificates. If an interval bundle is split into several files, the
verifier combines all their intervals before checking global coverage. The verifier uses only the Python standard library. The data
file records adjacency encodings and integer homomorphism counts; its
counts are not trusted in a full verification. The verifier regenerates
the complete host catalog, reconstructs every count from adjacency, and
then contracts the exact integer factors with the defining coefficients.
An injective-pattern count may be computed by assigning the pattern
vertices to distinct host positions one at a time and checking every
required edge when its second endpoint is assigned. If isolated pattern
positions are omitted during this search, their assignments contribute
the factorial of the number of remaining host positions. This enumerates
all edge-preserving bijections exactly.

The adjacency encodings are the elementary graph6 encodings for orders
at most nine: subtract $63$ from the first character code to obtain the
order, then read six bits per remaining character, also offset by $63$.
These bits specify edges in the order
\[(0,1),(0,2),(1,2),(0,3),(1,3),(2,3),\ldots.\]
Unused final padding bits
are discarded. This encoding convention is distinct from the integer
codes used to order rooted coordinates in
Section~\ref{subsec:coordinates}.

The check concerns a universal coefficient identity, not eigenvalues of
a sample of small graphs. The hosts index the possible outcomes of nine
formal samples in an arbitrary weighted graph. Once the analytic
positivity and sampling identities are proved, their finite exhaustive
coefficient verification applies to graphs of every order. Conversely,
a successful coefficient check proves only the stated conditional
interval inequality. The analytic core reduction and density pruning
are provided by Theorem~\ref{thm:core} and Corollary~\ref{cor:interval}.

For $r=1/30$, the supplied certificates cover the following nine
closed intervals. Their coefficient identities have been reconstructed in
integer arithmetic. Each listed rational margin satisfies
$\gamma_J\le-\delta_i$ for every one of the $1141$ nine-position hosts
on the indicated interval; the comparisons are exact, including the
lifted order-eight certificates.
\begin{center}
\begin{tabular}{c|c|c|c}
 &$\ell$&$b$&$\delta_i$\\\hline
 $I_1$&$1/28$&$1/10$&$10^{-9}$\\
 $I_2$&$1/10$&$3/25$&$10^{-10}$\\
 $I_3$&$3/25$&$13/100$&$10^{-9}$\\
 $I_4$&$13/100$&$3/20$&$10^{-8}$\\
 $I_5$&$3/20$&$17/100$&$10^{-9}$\\
 $I_6$&$17/100$&$9/50$&$10^{-8}$\\
 $I_7$&$9/50$&$1/5$&$10^{-7}$\\
 $I_8$&$1/5$&$7/30$&$10^{-6}$\\
 $I_9$&$7/30$&$77/200$&$10^{-7}$
\end{tabular}
\end{center}
The verifier compares the rational endpoints exactly.
Their union is $[1/28,77/200]$, so no intervening density range or shared
endpoint is omitted.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that an admissible graph on $n\ge1$ vertices satisfies
$q_{\min}(G)\ge n/30$. Give each vertex weight $1/n$.
The weighted extremal reduction of Theorem~\ref{thm:core} supplies a
positive weighted induced subgraph with $q=S_H(w)\ge1/30$.
Corollary~\ref{cor:interval} puts its edge density in
$[1/28,77/200]$. Choose an interval $I_i$ containing that density.
All matrix and scalar terms defining its certificate are nonnegative
under the proved core hypotheses. Equations~\eqref{eq:certificate-expression}
and~\eqref{eq:certificate-coefficients}, together with the verified margin,
give
\[
 0\le\Phi(H,w)=\sum_{J\in\mathcal H_9}\gamma_J y_J
       \le-\delta_i\sum_{J\in\mathcal H_9}y_J=-\delta_i<0,
\]
a contradiction. The reduction and sampling identities are finite and
exact, so this argument has no asymptotic restriction on $n$.
\end{proof}

The source archive contains \texttt{anc/verify.py},
\texttt{anc/proof-data.json}, and the two certificate files
\texttt{anc/certificates-1.json} and \texttt{anc/certificates-2.json}.
From the archive's root directory the full verification command is
\begin{verbatim}
python3 anc/verify.py --certificate anc/certificates-1.json \
    anc/certificates-2.json
\end{verbatim}
The verifier requires Python~3.10 or later and only its standard library.
The proof-data file is located relative to the verifier. Full verification
reconstructs the catalog and its counts before checking all coefficients,
the margins in the table, and the interval cover.

Numerical semidefinite and linear optimization were used to discover the
certificates, using Clarabel~\cite{Clarabel} and the dual-simplex methods
described by Huangfu and Hall~\cite{HuangfuHall}. Graph isomorphism tools
of McKay and Piperno~\cite{McKayPiperno} were used during construction.
The final verification does not require these packages or trust their
floating-point outputs. It checks integer Gram factors and exact counting
identities by the algorithms specified above. The supplied computational
check is distinct from formal verification in a proof assistant.

\section*{Acknowledgements}
The author was supported by the NRDI grant KKP~138270.
OpenAI Codex assisted with mathematical development, literature
searches, programming, and drafting. The author selected and directed
the investigation; independent computational checks and agent reviews
were used during preparation. These checks are not formal verification
in a proof assistant.

\end{document}